\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={Joint Costs and Entropy Profiles of Addition--Multiplication Chains}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\title[Joint costs and entropy profiles]{Joint Costs and Entropy Profiles of Addition--Multiplication Chains}
\author{Luca Blanchi}
\date{December 30, 2026}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
How much shorter can an addition--multiplication chain be if it computes several integers together? We record the minimum chain length for each subtuple and show that every almost entropic vector occurs as a limiting normalized cost profile. We leave open whether every limiting cost profile is almost entropic, or even submodular. For rounded powers $\lfloor n^{a_i}\rfloor$ of a common integer and almost every positive exponent vector, we characterize the almost entropic profiles that occur and count the inputs realizing them to exponential order. With vanishing tolerances on the individual costs and the joint saving, each attainable saving of $s$ in normalized units reduces the counting exponent by $s$. For fixed positive budgets we characterize feasibility without any tolerance and give the second term in the logarithm of the number of feasible inputs. We also obtain a two-term asymptotic for the largest cost difference between two subfamilies on each dyadic interval. By imposing linear relations on binary blocks we also realize prescribed profiles to second order for finite nonnegative combinations of rational subspace ranks. This includes every admissible almost entropic profile on at most three outputs.
\end{abstract}
\maketitle

\section{Joint costs}

How much can one save by computing several integers together? Start with $1$ and append sums or products of two earlier entries, allowing repetition. Write $\ell(Y_I)$ for the shortest length of a chain containing the entries $Y_i$ with $i\in I$, where $I\subseteq U=\{1,\ldots,m\}$. Each set has its own minimum. In particular a chain of minimum length for $U$ need not compute any given pair optimally.

Consider two integers with many identical blocks of binary digits. A chain can build a common block once and shift it into place in both integers. With several outputs, different blocks may be shared by different subfamilies. Joint entropy measures the information in each subfamily, and the classical correspondence with description lengths \cite{hrsv} suggests a lower bound for its arithmetic cost. Given a finite random vector, we encode correlated letters in the binary digits of integers so that the normalized cost of every subtuple approaches the corresponding joint entropy.

All logarithms are binary. For fixed $m$ and positive integers of $O(L)$ bits we study limits as $L\to\infty$ of the functions
\[
 c_L(I)=\frac{\log L}{L}\ell(Y_I),\qquad
 k_L(I)=\frac{C(Y_I\mid L)}{L},
\]
where $C$ denotes plain Kolmogorov complexity for a fixed universal machine. Set both functions to zero at the empty set. Call a realization of a cost profile $r$ \emph{matched} if $c_L$ and $k_L$ both tend to $r$. Write $\mathcal E_m$ for the closed cone generated by $I\mapsto H(Z_I)$ for finite random vectors $Z$. Its elements are called almost entropic.

For almost all $L$-bit integers the cost is asymptotic to $L/\log L$ by Moreira \cite[pp.~348--349]{moreira}. His model allows subtraction, but his upper bound uses only addition and multiplication. See also \cite[Theorem 5]{sj} and \cite[Proposition 6.4]{poly}. For $Y_i=\lfloor n^{a_i}\rfloor$ with $L=\lfloor\log n\rfloor$, the lower limit of $c_L(i)$ is $(a_i-1)_+$ for almost every $a_i>0$ \cite[Section 7]{rig}. Here and below $r(i)$ abbreviates $r(\{i\})$. Even when all these lower limits vanish, attaining them together is usually impossible.

Fix $a\in(0,\infty)^m$. Let $\mathcal P(a)$ consist of the cost profiles obtained along sequences $n\to\infty$ for these rounded powers. Put
\[
 A(I)=\sum_{i\in I}a_i,\qquad
 g(I)=A(I)-\min\{1,\max_{i\in I}a_i\},\qquad g(\varnothing)=0.
\]
Let $N_L(r,\epsilon)$ count the integers $2^L\le n<2^{L+1}$ with $\|c_L-r\|_\infty<\epsilon$, and $N_L^*(r,\epsilon)$ those satisfying in addition $\|k_L-r\|_\infty<\epsilon$.

\begin{theorem}\label{main}
For Lebesgue almost every $a$,
\[
 \mathcal P(a)\cap\mathcal E_m
 =\{r\in\mathcal E_m:r(i)\le a_i,\ r(I)\ge g(I)\text{ for all }i,I\}.
\]
This is exactly the set of profiles admitting a matched realization. For every $r$ in this set,
\[
 \lim_{\epsilon\downarrow0}\liminf_{L\to\infty}
 \frac{\log N_L^*(r,\epsilon)}{L}
 =\lim_{\epsilon\downarrow0}\limsup_{L\to\infty}
 \frac{\log N_L(r,\epsilon)}{L}
 =1-A(U)+r(U).
\]
Here $\log 0=-\infty$. The upper bound holds for every cost profile.
\end{theorem}

\begin{theorem}\label{budgets}
For almost every $a$ and every function $b$ on subsets of $U$, some $c\in\mathcal P(a)$ satisfies $c\le b$ if and only if there are $0\le x_i\le a_i$ with
\[
 g(I)\le\sum_{i\in I}x_i\le b(I)\quad(I\subseteq U).
\]
One may require $\sum_i x_i=g(U)$. The minimal profiles are precisely the additive functions satisfying these lower and singleton bounds with this total.
\end{theorem}

For almost every pair $0<a_1<a_2<1$, the minimal pairs of individual costs run along the segment $(x,a_1-x)$, $0\le x\le a_1$, with joint cost $a_1$. In fact for two outputs the intersection in Theorem~\ref{main} gives the whole set. Any monotone subadditive pair profile is the sum of private weights $r(12)-r(2),r(12)-r(1)$ and a common weight $r(1)+r(2)-r(12)$, hence is almost entropic. Here $12$ denotes $\{1,2\}$.

For rounded powers the main difficulty is to impose the desired correlations by varying just one integer. Section~\ref{real} arranges the digits so that whenever a block must be prescribed, all the digits determining it are already known.

Is every cost profile submodular? Does every cost profile belong to $\mathcal E_m$? Both questions remain open here. At finite scale submodularity fails already for $7,17,21$. The pairs containing $21$ have cost five, as does $21$ alone, while the triple has cost seven. For a finite check start from $\{1\}$ and at each step adjoin any sum or product strictly above the current maximum and at most $21$. The numbers of distinct sets through step six are $1,1,2,8,41,217,1047$. At step five both pairs occur separately, and no set through step six contains the triple. One more step suffices via $1,2,3,4,7,16,17,21$. Sorting distinct entries is legitimate by positivity.

Section~\ref{sharing} counts inputs with a prescribed saving and distinguishes exact budgets from limiting ones. Theorem~\ref{second} gives a second-order realization for linear ranks. In Section~\ref{upper} we obtain an almost entropic upper bound from joint digit frequencies. Section~\ref{squares} gives a computable sequence of squares on which the description, arithmetic and digit profiles tend respectively to $0,1/2,1$.

\section{From letters to integers}

We use two elementary bounds. A tuple obtainable in $t$ steps has a description of length at most
\begin{equation}\label{code}
 t\log(t+1)+O_m(t+1).
\end{equation}
Indeed, discard unused gates and number the remaining gates in order of discovery, first from the ordered outputs and then from the operands of each numbered gate in turn. Of the $2s$ operand slots of $s$ remaining gates, at least $s-m$ introduce new gates. Record these slots and the operations in $3s$ bits. Only the other slots and the outputs need indices, with zero reserved for the input. This is the tuple count of \cite[Lemma 7.1]{rig}, extending Moreira's single-output bound \cite[Theorem 1]{moreira}.

For an upper bound we allow any finite alphabet. If a binary string represents zero, omit it throughout. Powers $2^j$ with $j=O(L)$ cost $O(\log L)$ steps each by repeated squaring. Thus a bounded number of concatenations, with zero padding, has negligible cost.

\begin{lemma}\label{letters}
Fix a finite alphabet and finitely many binary functions on it. Given a word of length $N$ with empirical distribution $p$, the strings obtained by applying these functions letter by letter can be constructed together in at most
\[
 (H(p)+o(1))N/\log N
\]
steps, uniformly in the word.
\end{lemma}
\begin{proof}
Assume the alphabet has at least two letters, adjoining one if necessary. Fix $0<\eta<1$ and assign letter $x$ weight $-\log((1-\eta)p(x)+\eta u(x))$, where $u$ is uniform. The weights lie between two positive constants depending only on the alphabet and $\eta$. Cut the word into windows of length $\lfloor N/\log^2 N\rfloor$ and a possible remainder. Within each window take successive maximal pieces of weight at most $b=\log N-7\log\log N$. Only the last piece can weigh less than $b-O_\eta(1)$. There are at most
\[
 \frac{N(H(p)-\log(1-\eta))}{b-O_\eta(1)}+O(\log^2 N)
\]
pieces. For each of the $O_\eta(\log N)$ possible lengths there are at most $2^b$ distinct pieces, since each has product probability at least $2^{-b}$.

Tabulate their binary images by doubling and addition. Also tabulate the powers of two up to the window length in the exponent. Within each window, for each distinct piece sum $2^j$ over its starting positions $j$, counted from the low end. This costs at most one addition per occurrence. Multiply each sum by each corresponding image and add the contributions for each output. The same sums serve all outputs, and the shifted pieces do not overlap. Apart from forming the sums, the cost including concatenation is
$O_\eta(N/\log^2 N+2^b\log^3 N)=o(N/\log N)$.
Let $\eta$ decrease to zero.
\end{proof}

In particular a fixed number of strings of total length $b=O(L)$ costs at most $(b+o(L))/\log L$ by applying the lemma to each string of length at least $L/\log^2 L$ and writing shorter ones directly. Thus $c_L$ is bounded and \eqref{code} gives $k_L\le c_L+o(1)$.

\subsection{Two facts about entropy}

A random vector is quasi-uniform if each projection is uniform on its support. Write $H_I$ for its projected entropies. Each projected value has exactly $2^{H_U-H_I}$ completions.

\begin{lemma}\label{facts}
Every $r\in\mathcal E_m$ can be approximated by $H/T$ for quasi-uniform vectors and arbitrarily large integers $T$. Every limit of the profiles $k_L$ belongs to $\mathcal E_m$.
\end{lemma}
\begin{proof}
We recall the type class argument behind the group approximation of Chan and Yeung \cite{cy}. Approximate the coefficients in a finite conic sum by rationals and take independent products after clearing denominators. Approximate the resulting law by a rational law. For $n$ a multiple of its denominator take the uniform distribution on strings with exactly the specified joint frequencies. Permutations of positions act transitively on each projected type class, so the projections are uniform. By the multinomial formula their entropies are $n$ times the projected entropies of the rational law up to $O(\log n)$. Divide by $n$ times the cleared denominator.

For the converse direction of the entropy and complexity correspondence \cite{hrsv}, suppress the condition $L$. We use
\[
 C(x,y)=C(x)+C(y\mid x)+O(\log L)
\]
for strings of $O(L)$ bits. The upper bound follows by concatenation. Enumerate distinct pairs described in at most $s=C(x,y)$ bits. If the fibre at $x$ has size in $[2^j,2^{j+1})$, its enumeration index describes $y$ given $x$ in $j+O(\log L)$ bits. At most $2^{s+1-j}$ fibres reach size $2^j$, so enumerating them at first crossing gives the other bound.

Put $t_I=C(Y_I)$. Enumerate without repetition tuples $z$ of the same linear size bound with
\[
 C(z_I)\le t_I,\qquad C(z_U\mid z_I)\le t_U-t_I+D\lceil\log L\rceil
\]
for every $I$. A fixed large integer $D$ includes $Y$. The log cardinality is at least $t_U-O(\log L)$ since the thresholds and an enumeration index describe $Y$. Under the uniform law on this finite set, each projection has entropy at most $t_I+1$ by counting and at least $t_I-O(\log L)$ by the fibre bound. Divide by $L$.
\end{proof}

\begin{proposition}\label{free}
Fix $b_i\ge0$. Among sequences of positive integers $Y_i=Y_i(L)$ of bit lengths $b_iL+o(L)$, the possible matched limits are precisely $r\in\mathcal E_m$ with $r(i)\le b_i$.
\end{proposition}
\begin{proof}
Necessity follows from Lemma~\ref{facts} and the binary description. Fix an approximation $H/T$ and take $N=\lfloor L/T\rfloor$ joint letters whose string has complexity at least $NH_U-O(1)$ by counting. Each projected string has complexity at least $NH_I-O_T(\log L)$ by indexing its completions. Encode letter $i$ injectively in $\lceil H_i\rceil$ bits, where $H_i=H_{\{i\}}$. Concatenate its bit planes, one string of length $N$ per bit, and put a leading one above them, padding to the desired width if needed. The design and lengths recover the projected strings. Lemma~\ref{letters} constructs their planes at cost at most $(H_I+o(1))N/\log N$, since the projected alphabet has size $2^{H_I}$. Choose successively closer approximations, letting $L$ grow sufficiently large for each fixed design. Any excess width is $o(L)$.
\end{proof}

\section{How many inputs can have low cost?}

Work on a compact box of positive exponents with Lebesgue measure. Write $P_i=\lfloor n^{a_i}\rfloor$, $l_i=\lceil a_i(L+1)\rceil+1$ and pad $P_i$ on the left to $l_i$ bits. Then $\log P_i=l_i+O(1)$ uniformly, with constants depending on the box. Write $l(I)=\sum_{i\in I}l_i$.

\begin{lemma}\label{volume}
Almost surely, uniformly on $2^L\le n<2^{L+1}$,
\[
 C(P_I\mid L)\ge g(I)L-O(\log L).
\]
Moreover for $K=m+3$, eventually for all integers $0\le t\le l(U)$,
\begin{equation}\label{rare}
 \#\{n:2^L\le n<2^{L+1},\ C(P_U\mid L)\le t\}
 \le 2^{L-l(U)+t+K\log L}.
\end{equation}
\end{lemma}
\begin{proof}
Fix the length vector and the input. A specified value $y_i$ restricts $a_i$ to an interval of length $O(1/(Ly_i))$. Integrating the count in \eqref{rare} on this length cell therefore gives $O(2^{L-l(U)+t})$. Markov's inequality gives failure probability $O(L^{-K})$ per cell and threshold. There are $O(L^{m+1})$ such pairs, so Borel--Cantelli gives \eqref{rare}.

For nonempty $I$ and a specified tuple $y_I$, summing over inputs costs a factor $2^L$. There is a second bound when the largest value $y_p$ is small. Fix $a_p$. The possible $\log n$ lie in an interval of length $O(1/y_p)$, so each remaining $a_i$ lies in an interval of length $O(1/(Ly_i))$, since $y_i\le y_p$. Integrate over $a_p$. Taking the better bound, the measure for some input on this length cell is
\[
 O\left(2^{-l(I)+\min(L,\max_{i\in I}l_i)}\right).
\]
The exponent is $-g(I)L+O(1)$. Counting descriptions shorter than $l(I)-\min(L,\max_{i\in I}l_i)-K\log L$ and summing as before proves the claim. Countably many boxes exhaust the domain.
\end{proof}

This proves necessity in Theorem~\ref{main}. For the frequency bound use \eqref{code} with $t=(r(U)+\epsilon)L+o(L)$ in \eqref{rare}, rounding up and using the trivial count if $t>l(U)$. Let $\epsilon$ tend to zero.

\begin{proof}[Reduction of Theorem~\ref{budgets} to Theorem~\ref{main}]
Order the exponents increasingly. On a subsequence realizing $c$, extract limits
\[
 x_i=\lim C(P_i\mid P_1,\ldots,P_{i-1},L)/L.
\]
Then $0\le x_i\le a_i$. By the chain rule, dropping conditions outside $I$ gives $\sum_{i\in I}x_i\le c(I)$. On each prefix $[j]$ the sum equals the limiting description rate, hence is at least $g([j])$. The nonnegative deficits $a_i-x_i$ on $I$ sum to at most their sum on $[\max I]$, at most $\min(1,a_{\max I})$. This gives the lower bound on every subset.

Increase the last deficit until the total deficit is $\min(1,a_m)$. This respects the prefix bounds and keeps $x_m\ge0$. Every such additive profile belongs to $\mathcal E_m$ by independent private bits, so Theorem~\ref{main} gives sufficiency. Two comparable additive profiles of the same total coincide. Since every profile dominates one of these, this also proves minimality.
\end{proof}

For a fixed reference family, \cite[Theorem 7.3]{rig} compares its cost with that of a single new output for almost every new exponent. When the entire exponent vector is generic we can compare two arbitrary subfamilies on each dyadic interval. The second term uses Theorem~\ref{second} below.

\begin{corollary}\label{comparison}
For almost every $a$ and all $I,J\subseteq U$, put
\[
 d=\min\{A(J\setminus I),\,A(J)-g(I)\}.
\]
Then, as $L\to\infty$,
\[
 \max_{2^L\le n<2^{L+1}}\bigl(\ell(P_J)-\ell(P_I)\bigr)
 =d\left(\frac{L}{\log L}+\frac{L\log\log L}{(\log L)^2}\right)
 +O_a\left(\frac{L}{(\log L)^2}\right).
\]
\end{corollary}
\begin{proof}
Write $F_L$ for the expression in parentheses and $E_L=L/(\log L)^2$. By \eqref{uppercost}, adjoining the missing outputs costs at most $A(J\setminus I)F_L+O_a(E_L)$. Alternatively, $\ell(P_J)\le A(J)F_L+O_a(E_L)$, while Lemma~\ref{volume} and \eqref{lowercost} give $\ell(P_I)\ge g(I)F_L-O_a(E_L)$. Both estimates are uniform in $n$.

For the reverse bound we construct a profile $r$ with $r(J)-r(I)=d$. Start with independent weights $a_i$. If $I$ is empty use this profile unchanged. Otherwise choose $u\in I$ maximizing $a_u$ and put $D=I\setminus J$, $h=\min(1,a_u)$. If $u\in D$, delete weight $h$ at $u$. If $u\in J$, share weight $\min(h,A(D))$ of $u$ with the coordinates of $D$, using disjoint portions of sizes at most their respective $a_i$ and replacing the same amounts of private weight there. In both cases
\[
 r(J)=A(J),\qquad r(I)=A(I)-\min(h,A(D)).
\]
Since $A(J)-A(I)+A(D)=A(J\setminus I)$, the difference is $d$.

When $I$ is nonempty only sets containing $u$ can lose weight, and at most $h$. Thus $r\ge g$ in all cases. Each private or shared weight multiplies the rank of a single rational line placed on the corresponding tracks. Theorem~\ref{second} therefore gives an input on every sufficiently large dyadic interval realizing both costs to within $O_a(E_L)$ of $r(I)F_L$ and $r(J)F_L$, respectively.
\end{proof}

\section{Correlated digits of rounded powers}\label{real}

Fix an exponent vector satisfying Lemma~\ref{volume} and a target $r$ on the right of Theorem~\ref{main}. A change of input can control roughly $L$ bits. Output $i$ has about $a_iL$ bits, so when $a_i>1$ we leave its last $(a_i-1)L$ bits unrestricted. We first separate their contribution to the target.

\subsection{Private information}

We use the tightening property of Mat\'u\v{s} and Csirmaz \cite[Theorem 1 and Corollary 2 of the preprint]{mc}. If $r\in\mathcal E_m$ and $0\le p_i\le r(U)-r(U\setminus\{i\})$, then
\[
 r_0(I)=r(I)-\sum_{i\in I}p_i
\]
is almost entropic. Indeed the tight part obtained by removing all private increments is almost entropic, and one can add back any nonnegative private weights.

Take $b_i=\min(1,a_i)$ and $p_i=a_i-b_i$. For $a_i>1$ the required increment follows from $r(U)\ge A(U)-1$ and $r(U\setminus\{i\})\le A(U)-a_i$. Order the indices by increasing $b_i$. Then
\begin{equation}\label{deficits}
 r_0(i)\le b_i,\qquad \sum_{k\le i} b_k-r_0([i])\le b_i.
\end{equation}

\subsection{Labels with arbitrary prefixes}

We want to encode a quasi-uniform vector by binary labels of widths $w_i$ close to $Tb_i$. Some initial bits of each label will be read directly from the output. We must be able to complete any such prefix, whatever letters were selected on the earlier coordinates.

Fix $0<\lambda<1/2$. By Lemma~\ref{facts} choose $H/T$ within $\delta$ on every subset of
\[
 I\longmapsto (1-\lambda)^2r_0(I)+\lambda(1-\lambda)\sum_{i\in I}b_i.
\]
Put $\Delta_i=H_{[i]}-H_{[i-1]}$ and
\[
 w_i=\lceil T((1-\lambda)b_i+2\delta)\rceil,\quad
 F_i=\max(0,\lfloor\Delta_i-\delta T\rfloor),\quad d_i=w_i-F_i.
\]
Here $F_i$ counts free bits and $d_i$ counts bits to prescribe. We have $F_i\le H_i\le w_i$ and $0\le H_U-\sum_i F_i\le m(\delta T+1)$. By \eqref{deficits},
\[
 \sum_{k\le i}d_k
 \le T(1-\lambda)^2b_i+(3m+1)\delta T+2m
 \le w_i<Tb_i
\]
for sufficiently small $\delta$ and then sufficiently large $T$. The independent term in the approximation gives the slack between $(1-\lambda)^2$ and $1-\lambda$.

Label each marginal alphabet by a uniformly random injection into $w_i$ bits. Given an earlier tuple in the support, exactly $2^{\Delta_i}$ next letters are possible. If $F_i>0$, sampling without replacement misses a specified $F_i$-bit prefix with probability at most $\exp(-2^{\delta T})$. There are only exponentially many contexts and prefixes in $T$. Fix successful injections and a rule choosing one extension for each context and prefix. The choice may use all earlier letters. The label itself depends only on the chosen letter, so we can later construct any projection from its own alphabet.

\subsection{When can a suffix be prescribed?}

Use $R$ copies of this construction. On track $i$ each copy needs $F_i$ free positions followed logically, though not necessarily consecutively, by $d_i$ prescribed positions. Each track corresponds to one power. At most one track can prescribe a bit at any time.

For example, take two copies on two tracks of widths $2$ and $3$, each with a one-bit suffix. Number the slots from zero. On the first track read the two one-bit prefixes in slots $0,1$ and prescribe the suffixes in slots $2,4$. On the second track read the two-bit prefixes in slots $(0,1)$ and $(2,4)$ and prescribe the suffixes in slots $3,6$. Thus while prescribing a bit on the first track in slot $2$, we can already read part of the next prefix on the second. By slot $3$ both prefixes of the first copy are known, so its second suffix can depend on its first letter.

\begin{lemma}\label{schedule}
Let $B=\max_i w_i$. All prescribed bits can be put in distinct integer slots, those of copy $j$ on track $i$ in
\[
 [jw_i,Rw_i+B),\qquad 1\le j\le R.
\]
On each track use its first $RF_i$ slots with no prescription on that track, starting at time zero, for the successive prefixes. Before time $jw_i$ the prefixes through copy $j$ on all tracks $k\le i$ have been read.
\end{lemma}
\begin{proof}
Apply Hall's theorem to the intervals of allowed slots. It suffices to bound the number of jobs whose intervals are contained in any $[s,t)$, $s\ge0$, by its length, by splitting unions into interval components. If any jobs qualify, let $w_*$ be the largest width among them. Each contributing track contributes at most $R+1-s/w_*$ copies. The sum of $d_k$ over widths at most $w_*$ is at most $w_*$ by the prefix bound, including ties. Thus demand is at most $(R+1)w_*-s\le t-s$.

Before $\tau=jw_i$ an unfinished track $k\le i$ has used at most $\lfloor\tau/w_k\rfloor d_k$ prescribed slots. At least $\lfloor\tau/w_k\rfloor F_k\ge jF_k$ slots were free. A finished track had $Rw_k+B-Rd_k\ge RF_k$ free slots.
\end{proof}

At the start of slot $jw_i$ choose the letter on track $i$ in copy $j$, breaking ties within a copy by increasing track index. All earlier letters of that copy have then been chosen, even if their suffixes have yet to be written.

\subsection{Choosing the common input}

Put $Q=RT+B+1$. Take $R$ large enough that $Rw_i+B<a_iQ$ for every $i$. For large $L$ set
\[
 W=\lfloor L/Q\rfloor,\qquad S=\lceil\sqrt L\rceil,\qquad N=W-2S.
\]
On each track read the padded word of length $l_i$ from the high end in blocks of $W$ bits. Slot $s$ uses the middle $N$ bits of block $s$, starting at $s=0$. All scheduled blocks fit. Run the same schedule in each of the $N$ columns separately. Thus one prescribed slot specifies a whole string of $N$ bits on a single track.

Start with the real interval $[2^L,2^{L+1})$. At the start of slot $s$ keep disjoint half-open intervals of lengths comparable to $2^{L-sW}$ on which all earlier relevant blocks are fixed. If a string is prescribed on track $i$, it is already determined on each interval. In the image under $x\mapsto x^{a_i}$ this string recurs with period $2^{l_i-sW-S}$ and is attained on intervals of length $2^{l_i-(s+1)W+S}$. Since the derivative is comparable to $2^{(a_i-1)L}$, the image spans $\asymp 2^S$ periods. A full occurrence has preimage length comparable to $2^{L-(s+1)W+S}$, so it contains an interval of length $2^{L-(s+1)W}$. Keep one. At an idle slot keep at least a constant times $2^W$ disjoint intervals of this latter length in each parent.

Cut each child at changes of the prefixes through $(s+1)W$ bits on all tracks with $s<Rw_i+B$. The same derivative estimate bounds the number of cuts by a constant. Retain a longest piece. This proves the induction with constants depending only on $a$ and the fixed design. There are $RD$ prescribed slots, where $D=\sum_i d_i$, and $t=RB+B\le Q-1$ slots in all. The $2^{(t-RD)W-O(1)}$ or more final intervals each contain $\gg 2^{L-tW}$ integers. We have obtained at least
\begin{equation}\label{many}
 2^{L-RDW-O(1)}
\end{equation}
inputs.

\subsection{All projections at once}

By \eqref{rare}, all but a vanishing fraction of these inputs have
\[
 C(P_U\mid L)\ge l(U)-RDW-\epsilon L.
\]
If the threshold is negative this is automatic. Put $E_I=\sum_{i\in I}(l_i-Rw_iN)$, the number of bits outside the labels. For each remaining input,
\begin{align*}
 C(P_I\mid L)&\ge E_I+RN H_I-RN\Big(H_U-\sum_i F_i\Big)\\
 &\qquad{}-RD(W-N)-\epsilon L-O(\log L),\\
 \ell(P_I)\log L&\le E_I+RN H_I+o(L).
\end{align*}
Indeed, from $P_I$ recover the projected letters by inverting the labels on those tracks. Index all their completions together in at most $RN(H_U-H_I)+1$ bits and give the $E_{U\setminus I}$ unused bits on the other tracks. This describes $P_U$. The design is fixed, and the lengths require only $O(\log L)$ bits. No description of the real exponents is needed. Conversely, apply Lemma~\ref{letters} to the $N$ projected letters of each copy. Their empirical entropy is at most $H_I$ since the projected support has size $2^{H_I}$. This constructs the bit planes of the labels. Then write the unused strings directly by the binary bound of Section 2. There are boundedly many planes and gaps for a fixed design. Shifts and additions put them in their assigned positions.

First let $L$ grow with the design fixed. Now take designs with $\lambda\downarrow0$, $\delta=o(\lambda)$, $\delta T\to\infty$ and $B/Q\to0$, choosing $R$ last. Then
\[
 E_I/L\to\sum_{i\in I}p_i,\quad RN H_I/L\to r_0(I),\quad
 RDW/L\to A(U)-r(U).
\]
The two loss terms before $\epsilon L$ are $o(L)$ in these successive limits. For any prescribed tolerance take $\epsilon$ smaller, fix a sufficiently accurate design and then use every sufficiently large $L$. By \eqref{code} both profiles meet the tolerance, and \eqref{many} gives the required lower frequency even when its limiting exponent is zero. Lemma~\ref{volume} was uniform in all integer thresholds, so the exceptional set is independent of the target. This completes the proof of Theorem~\ref{main}.

\subsection{Beyond linear rank}

For $m\ge4$ almost every $a$ admits a matched profile violating Ingleton's inequality for linear ranks \cite{dfz}. Use the four-atom example of \cite[p.~457]{hrsv}, complementing one input and one output. For independent fair bits $C,D$ take $A=C\wedge D$ and $B=C\vee D$. Writing $I$ for mutual information and $H_2$ for binary entropy, we have
\[
 I(A;B)=2H_2(1/4)-3/2>0
 = I(A;B\mid C)+I(A;B\mid D)+I(C;D),
\]
since given either input one output is constant. Extend by constant variables and multiply the entropy vector by $\gamma>0$. Add private weights $a_i-\gamma H_i$. For small enough $\gamma$ these are positive and the deficits from $A(I)$ are at most $\gamma\sum_i H_i<\min_i b_i$. Private weights cancel from the inequality, so Theorem~\ref{main} applies.

\section{Sharing and exact cost bounds}\label{sharing}

Write $x(I)=\sum_{i\in I}x_i$ for an ordinary vector $x$, and put
\[
 X=\{x:0\le x_i\le a_i,\ x(I)\ge g(I)\text{ for every }I\}.
\]
Throughout this section take distinct exponents satisfying Lemma~\ref{volume}. When using Theorem~\ref{main} we also assume its full-measure conclusion.

\subsection{The price of sharing}

Suppose the individual costs tend to $x_i$. Then $x\in X$ by subadditivity and Lemma~\ref{volume}. Computing the outputs together can save as much as the difference between $x(U)$ and the larger of the two obvious lower bounds on the joint cost.

For the conditional rate below, restrict to $|c_L(i)-x_i|<\epsilon$ for every $i$ and take the fraction of these inputs with $\sum_i c_L(i)-c_L(U)>s-\epsilon$. Take the lower and upper limits of its logarithm divided by $L$, then let $\epsilon$ decrease to zero.

\begin{corollary}\label{saving}
For fixed $x\in X$ the possible limiting savings $s=x(U)-c(U)$ form the interval
\[
 0\le s\le x(U)-\max\{\max_i x_i,g(U)\}.
\]
Among inputs with these individual costs, the fraction saving at least $s$ has exponential rate $-s$.
\end{corollary}
\begin{proof}
Monotonicity and the volume bound give the stated restrictions. Put $q=x(U)-s$. The profile $\min\{x(I),q\}$ dominates $g$ since $g$ is increasing. It is almost entropic. For rational data clear denominators, take independent coordinate spaces of the resulting dimensions and project their sum generically over $\mathbb Q$ to the prescribed total dimension. Every subset has the required rank, since finitely many nonzero minors can be kept nonzero simultaneously. Reduction modulo a sufficiently large prime preserves the ranks. Evaluating the resulting linear forms at a uniform vector gives these entropies up to scale. Approximation gives the real case.

Theorem~\ref{main} now gives a lower rate $1-A(U)+q$ for the numerator, using profile tolerance less than $\epsilon/(m+1)$. The reverse bound follows from $c_L(U)<q+(m+1)\epsilon$, \eqref{code} and \eqref{rare}. The denominator has rate $1-A(U)+x(U)$ by the same argument with the additive profile.
\end{proof}

In particular a submodularity defect of size $\delta>0$ has conditional rate at most $-\delta$. Indeed for any limiting profile with singletons $x_i$,
\[
 c(I\cap J)+c(I\cup J)-c(I)-c(J)
 \le x(I)-c(I)\le x(U)-c(U).
\]
Use $c(I\cup J)\le c(J)+x(I\setminus J)$ and then add the remaining outputs individually.

\subsection{Costs on a tree}

More generally suppose the observed sets form a laminar family of nonempty subsets containing $U$ and the singletons. Any two sets are nested or disjoint. Give each node $T$ a price $y_T$ and let $R(I)$ be the minimum cost of covering $I$ by nodes.

\begin{proposition}\label{tree}
The prices occur as limiting costs precisely when $0\le y_{\{i\}}\le a_i$, each internal price lies between the maximum and the sum of its children's prices, and $R\ge g$. With the tolerance convention of Theorem~\ref{main}, the counting exponent is $1-A(U)+y_U$.
\end{proposition}
\begin{proof}
Every extension is bounded above by $R$ by monotonicity and subadditivity. Under the local conditions $R(T)=y_T$. Indeed at each internal node the minimum is the smaller of its price and the sum of the children's covering costs. For rational prices the direct sum and projection argument of Corollary~\ref{saving} therefore realizes $R$ up to scale, working from the leaves upwards.

In fact $R$ is a finite nonnegative combination of rational subspace ranks even for real prices. Fix a minimizing cover of each subset. The nonnegative prices satisfying the child inequalities and keeping these covers optimal form a rational polyhedral cone. Decompose the prices along rational generators and use linearity of $R$ on this cone. Apply Theorem~\ref{main} for the lower count and \eqref{rare} with \eqref{code} at the root for the upper count.
\end{proof}

This recursion is the usual direct sum and truncation construction for laminar matroids \cite[Theorem 1.5]{fo}. To check $R\ge g$ it suffices to check prefixes in increasing order of $b_i$. Indeed $A-R$ is increasing by the singleton bounds, and a set and its shortest enclosing prefix have the same maximum $b_i$.

\subsection{The second term}

Set $H=\log L$, $J=\log H$ and $\beta=1+J/H$. The chain code \eqref{code} and $\ell(P_I)=O(L/H)$ give, uniformly in the input,
\begin{equation}\label{lowercost}
 k_L(I)\le (1-J/H)c_L(I)+O(1/H),\qquad
 c_L(I)\ge\beta k_L(I)-O(1/H).
\end{equation}
Conversely any fixed number of binary strings of total length $b=O(L)$ can be built in
\begin{equation}\label{uppercost}
 \beta b/H+O(L/H^2)
\end{equation}
steps or fewer. For a string of length $j<L/H^2$ use doubling and addition. Otherwise apply \cite[Lemma 7.2]{rig} at length $j$ with parameter one. Expanding $j/(\log j-\log\log j)$ gives the claim since $|\log(j/L)|\le 2J+O(1)$ and $j|\log(j/L)|=O(L)$.

A rational subspace rank is the function $I\mapsto\dim_{\mathbb Q}\sum_{i\in I} W_i$ for subspaces of a common finite-dimensional rational vector space.

\begin{theorem}\label{second}
For almost every $a$ the following holds for every finite nonnegative real combination $r$ of rational subspace ranks satisfying the bounds in Theorem~\ref{main}. For every sufficiently large $L$, at least $2^{(1-A(U)+r(U))L-O(1)}$ inputs satisfy, simultaneously for all $I$,
\[
 k_L(I)=r(I)+O(H/L),\qquad c_L(I)=\beta r(I)+O(1/H).
\]
The constants may depend on $a$ and the chosen representation of $r$.
\end{theorem}

Thus the coefficient of $L\log\log L/(\log L)^2$ in the chain length is $r(I)$. The description bound gives a matching upper count up to a polynomial factor by \eqref{rare}. Appendix~\ref{rankproof} proves the theorem by imposing linear relations directly on binary blocks. The signs in those relations require some care since a chain cannot subtract.

For at most three outputs this covers every almost entropic profile in Theorem~\ref{main}. We recall the linear representation of three-element polymatroids \cite[p.~12]{cc}. In the three-variable information diagram the private atoms $r(123)-r(jk)$ and conditional pair atoms $r(ik)+r(jk)-r(k)-r(123)$ are nonnegative by monotonicity and submodularity. The remaining atom is the difference between $r(i)+r(j)-r(ij)$ and the corresponding conditional pair atom. If it equals $-q<0$, every conditional pair atom is at least $q$. Subtract $q$ times the rank profile of $(1,0),(0,1),(1,1)$, whose conditional pair atoms are one and whose common atom is $-1$. The remaining atoms are nonnegative and are realized by copying independent coordinates. The Ingleton example in Section~\ref{real} shows why this reduction cannot work in general.

\subsection{Budgets without a tolerance}

Theorem~\ref{budgets} concerns limits. At a fixed scale the second term can exclude every input even when the limiting constraints are feasible. Let $B(I)>0$ for nonempty $I$ and write $M_L$ for the number of inputs satisfying $c_L(I)\le B(I)$ on all these sets. Put
\[
 \tau=\min_{x\in X}\max_{I\ne\varnothing}\frac{x(I)}{B(I)},\qquad
 D(t)=\max\{x(U):x\in X,\ x(I)\le tB(I)\ (I\ne\varnothing)\}
\]
where $D$ is defined for $t\ge\tau$.

\begin{theorem}\label{exact}
For almost every $a$ and each fixed $B$,
\[
 \min_{2^L\le n<2^{L+1}}\max_{I\ne\varnothing}\frac{c_L(I)}{B(I)}
 =\beta\tau+O(1/H).
\]
If $\tau\ge1$ then $M_L=0$ eventually. If $\tau<1$ then
\[
 \log M_L=(1-A(U)+D(1))L-D'_-(1)\frac{LJ}{H}+O(L/H).
\]
\end{theorem}
\begin{proof}
We first make the reduction to additive profiles uniform. For each input take $x_i=C(P_i\mid P_1,\ldots,P_{i-1},L)/L$ in increasing order of $b_i$. As in the proof of Theorem~\ref{budgets}, $x(I)\le k_L(I)+O(H/L)$ with equality to this accuracy on prefixes. Clipping each $x_i$ to $a_i$ changes it by $O(H/L)$. By Lemma~\ref{volume} each prefix deficit is at most $b_i+O(H/L)$ at its last index $i$. Increase each coordinate by $KH/L$ up to its cap. Each deficit drops by at least the smaller of itself and $KH/L$, so a fixed large $K$ repairs all prefixes. The resulting $x\in X$ satisfies
\[
 x(U)=k_L(U)+O(H/L),\qquad c_L(I)\ge\beta x(I)-O(1/H)
\]
by \eqref{lowercost}.

Conversely, uniformly for $x\in X$ even varying with $L$, at least $2^{(1-A(U)+x(U))L}$ inputs have $c_L(I)\le\beta x(I)+O(1/H)$. To see this put $d_0=0$ and $d_i=\lfloor L(A([i])-x([i]))\rfloor\le Lb_i$. In the padded expansion of $P_i$ prescribe zeros on $[d_{i-1}+S,d_i-S)$, counting bits from zero and skipping empty intervals. Here $S$ is a sufficiently large fixed integer.

Indeed for $u=n/2^L$ the first $l_i$ fractional bits of $z_i(u)=2^{a_iL-l_i}u^{a_i}$ give $P_i$. On $[1,2)$ its derivative lies between two positive constants. On a parent interval of length $2^{-d_{i-1}}$, the function $2^{d_{i-1}+S}z_i$ spans many periods modulo one. A full occurrence of the zero block has preimage length at least a constant times $2^{-d_i+S}$. Keep a half-open interval of length $2^{-d_i}$, shrinking arbitrarily for an empty block. The last interval contains at least $2^{L-d_m}$ grid points. The two remaining strings on track $i$ have total length $x_iL+O(1)$, so \eqref{uppercost} gives the assertion.

The two estimates imply the minimax formula. At $\tau=1$ the term $J/H$ dominates the error. For $\tau<1$ the finite linear program makes $D$ piecewise affine and locally Lipschitz at one. With $C$ sufficiently large, any counted input gives a feasible vector for $D(1/\beta+C/H)$. Use \eqref{rare} to bound its description count. Conversely apply the zero construction to an optimizer for $D(1/\beta-C/H)$. Thus
\[
 \log M_L=(1-A(U)+D(1/\beta))L+O(L/H).
\]
Expand from the left, using $J^2/H^2=O(1/H)$.
\end{proof}

Already for one exponent $a>1$ the budget $a-1$ is attained in the limit but eventually fails at every input. At budget $a$ we have $D(t)=\min(a,ta)$ near one, so the left derivative matters.

\section{An upper bound from translated digits}\label{upper}

Return to arbitrary tuples, padded to $N$ bits each, and use $L=N$. Index the bits from the low end by $G=\mathbb Z/N\mathbb Z$. Let $W_I(j)$ be the column of bits at position $j$ on the tracks in $I$. For $J$ uniform on $G$ put
\[
 h_N(I,F)=\frac{H((W_I(J+f))_{f\in F})}{|F|},\qquad
 b_{N,q}(I)=\min_{1\le |F|\le q}h_N(I,F)
\]
for nonempty sets $F\subseteq G$. The offsets can vary with $N$. Their number must stay bounded in the first limit, since taking $F=G$ gives at most $(\log N)/N$.

\begin{theorem}\label{sandwich}
Pass to a subsequence on which $c_N,k_N$ and all $b_{N,q}$ converge. Write $c,k$ for the first two limits and
$\tau=\lim_{q\to\infty}\lim_N b_{N,q}$. Then
\[
 k\le c\le\tau,\qquad k,\tau\in\mathcal E_m.
\]
\end{theorem}

For rounded powers take $N=\lceil BL\rceil$ with fixed $B>\max_i a_i$ and multiply the limiting profiles by $B$. Conditioning on $L$ instead of $N$ changes description lengths by at most $O(\log L)$.

The lower bound follows from Section 2. Two points require care for the upper bound. The minimizing offsets can differ between projections, and a chain must place the bits at their actual positions without division or subtraction.

\subsection{Common sets of offsets}

Fix $q$. For every nonempty $I$ choose a minimizing $F_I$, translated to contain zero. List all their offsets together with $1$ as $f_1,\ldots,f_r$, so $r\le1+q(2^m-1)$. Write
\[
 P_s=\Big\{\sum_{i=1}^r u_i f_i:0\le u_i<s,\ u_i\in\mathbb Z\Big\}.
\]
Even with collisions we have
\[
 |P_s-P_t|=|P_{s+t-1}|,\qquad |P_{2s}|\le 2^r|P_s|.
\]
Indeed the difference is a translate of a box image, and doubling the side gives a union of $2^r$ translates. Given $0<\epsilon<1/4$, choose an integer $M$ using the uniform bound on $r$ so that $(1+\epsilon)^M>2^r$. For any positive integer $t$, some $s$ among $Mt,(M+1)t,\ldots,(2M-1)t$ satisfies
\begin{equation}\label{small}
 |P_{s+t}|\le(1+\epsilon)|P_s|
\end{equation}
by multiplying successive ratios.

For such $s$, simultaneously for all nonempty $I$,
\begin{equation}\label{shear}
 h_N(I,P_s)\le \frac{|P_s-F_I|}{|P_s|} b_{N,q}(I)
 \le(1+\epsilon)b_{N,q}(I).
\end{equation}
Intersect $P_s$ with all translates of $F_I$ meeting it, counting once per origin even when translates coincide. Each point occurs $|F_I|$ times. By the entropy chain rule in a fixed order, each intersection contributes at least the sum of the corresponding conditional entropies given all preceding points of $P_s$. Its entropy is at most $|F_I|b_{N,q}(I)$ by translation invariance. This is the covering argument in the entropy infimum rule \cite[proof of Proposition 3.3]{dfr}. Finally $P_s-F_I\subseteq P_s-P_2$.

Taking $t=1$ gives $|P_s|\le C$ independently of $N$, with $C$ depending on $m,q,\epsilon$. The single scaled entropy vector in \eqref{shear} dominates $b_{N,C}$. Its limit points lie between $\tau$ and $(1+\epsilon)\lim_N b_{N,q}$. Let $q$ grow and $\epsilon$ decrease. Closure gives $\tau\in\mathcal E_m$.

\subsection{Packing and reconstruction}

Fix $I$ and $q$. Choose $k$ so that $(1-2^{-r})^k\le\epsilon$, using the upper bound on $r$ if needed. Starting with $t=\lceil1/\epsilon\rceil$, choose a side $s$ by \eqref{small}, replace $t$ by $s$ and repeat until we have $k$ sides. All are bounded independently of $N$. Pack disjoint translates of their sets $P_s$, largest side first, greedily to maximality at each stage. A previous tile of side $v$ excludes at most
$|P_v-P_s|\le(1+\epsilon)|P_v|$ origins for the current shape. If the uncovered fraction was $u$, at least $(u-\epsilon)N$ origins were available. Each new tile blocks at most $2^r|P_s|$ of these. Thus the uncovered fraction after $k$ stages is at most $\epsilon+(1-2^{-r})^k\le2\epsilon$.

Translate the entire packing by a common uniform shift. At each tile origin record a letter consisting of its shape index and the pattern of $I$-bits on the tile, ordered by offset. At uncovered points record the column with a separate tag. Put a blank elsewhere. For fixed $m,q,\epsilon$ the alphabet size is bounded. Since $1$ is a generator, each tile contains at least $1/\epsilon$ points for large $N$. The nonblank fraction $p$ is at most $3\epsilon$, so the empirical tag entropy is at most $H_2(p)+p\log(k+1)=o_{\epsilon\to0}(1)$ for fixed $m,q$, taking $k=O_{m,q}(1+\log(1/\epsilon))$.

Uncovered columns contribute at most $2m\epsilon$ further bits per position. For a shape with $n_s$ tiles the expected contribution of its patterns is at most
\[
 \frac{n_s}{N}H((W_I(J+f))_{f\in P_s}).
\]
Indeed the expected empirical distribution is the random translate law, and entropy is concave. By \eqref{shear} and disjointness the sum is at most $(1+\epsilon)b_{N,q}(I)$. Fix a translation attaining at most this bound on the sum.

For each shape $P_s$, offset $f\in P_s$ represented in $[0,N)$ and coordinate, project the letter to the corresponding bit, zero off that shape. Include uncovered points as a singleton shape. To undo cyclic wraparound cut the letter word at every $N-f$. On an interval starting at $a$ each projected string now needs just a left shift, by $a+f$ or $a+f-N$. Apply Lemma~\ref{letters} on each interval. There are boundedly many intervals, those shorter than $N/\log^2 N$ cost $o(N/\log N)$ in total, and the others have logarithmic length asymptotic to $\log N$. By concavity their length-weighted entropy sum is at most $N$ times the whole word's empirical entropy. Shift and add the disjoint contributions. Letting $N$ tend to infinity and then $\epsilon$ to zero gives $c(I)\le\lim_N b_{N,q}(I)$, proving Theorem~\ref{sandwich}.

\subsection{Consequences for entropy inequalities}

Write $e=c-k$, $d=\tau-c$. For $S=A\cap B$ and $T=A\cup B$, submodularity of $k$ and $\tau$ gives
\[
 \begin{aligned}
 c(S)+c(T)-c(A)-c(B)
 \le \min\{&e(S)+e(T)-e(A)-e(B),\\
            &d(A)+d(B)-d(S)-d(T)\}.
 \end{aligned}
\]
In particular equality with the digit bound on $A,B$ suffices for this submodular inequality, even if the two projections use different offsets. For three outputs equality on the three pairs suffices for submodularity, since disjoint sets obey subadditivity.

More generally if $d$ is additive then $c$ satisfies every homogeneous linear entropy inequality. Indeed $0\le d(i)\le\tau(U)-\tau(U\setminus\{i\})$ by monotonicity of $c$, so tightening as in Section~\ref{real} gives $c\in\mathcal E_m$.

\section{Squares with two strict inequalities}\label{squares}

\begin{proposition}
There is a computable sequence $Y_s=X_s^2$, $2^{s-1}\le X_s<2^s$, with $N=2s$ and
\[
 k_N\longrightarrow0,\qquad c_N\longrightarrow1/2,\qquad
 b_{N,q}\longrightarrow1\quad\text{for every fixed }q.
\]
\end{proposition}

Bassily and K\'atai \cite[Lemma 5]{bk} proved asymptotic independence at any fixed number of interior digit positions for polynomial values. For squares we give a direct estimate and use moments to control pattern frequencies in a single square uniformly over sets of offsets of bounded cardinality.

\begin{proof}
Choose $X$ uniformly from $0,\ldots,2^s-1$. Write $\xi_i=(-1)^{\mathrm{bit}_i(X^2)}$ and $D=\lceil\sqrt s\rceil$. For any fixed integer $r\ge1$ and distinct indices in $[D,2s-D)$,
\begin{equation}\label{signs}
 \left|\mathbb E\prod_{j=1}^r\xi_{i_j}\right|
 \ll_r (s+1)^{r+1}2^{-D/2}.
\end{equation}
Indeed the sign of bit $i$ as a function of its integer argument has a Fourier expansion modulo $2^{i+1}$ supported on odd frequencies by antiperiodicity. Its normalized coefficients have absolute sum $O(i+1)$ by the geometric series on a half interval, which bounds the coefficient at $0<h<2^{i+1}$ by $O(1/\min(h,2^{i+1}-h))$. In the product the largest index occurs once, so each frequency has reduced denominator $v=2^{1+\max i_j}$. For odd $a$,
\[
 \left|2^{-s}\sum_{0\le x<2^s}\exp(2\pi i ax^2/v)\right|
 \ll v^{-1/2}+2^{-s}v^{1/2}\log(2v).
\]
Every complete sum with a further linear term $bx/v$ in the phase has modulus at most $\sqrt{2v}$ by squaring and summing first at fixed difference $h$ of the arguments. Only $v\mid2ah$ contributes. Split into complete periods and a final interval, whose indicator has Fourier coefficient absolute sum $O(\log(2v))$ by the same geometric series estimate. This proves \eqref{signs}.

For any $r$-element offset set $F$, consider
\[
 N^{-1}\sum_{j\in G}\prod_{f\in F}\xi_{j+f}.
\]
Omit starts for which some index falls outside the middle range, changing the average by $O(rD/N)$. For a fixed integer $p\ge1$ the truncated average has $2p$-th moment $O_{p,r}(N^{-p})$. Expand and cancel repeated signs in pairs. A nonempty remainder has expectation smaller than any inverse power of $N$ by \eqref{signs}. For complete cancellation, the intersection graph of the $2p$ translates of $F$ has no isolated vertex, hence at most $p$ components. Choose one start per component. Each spanning tree edge fixes the next start up to a difference in $F-F$, giving only $O_{p,r}(N^p)$ choices in all.

Markov's inequality at threshold $N^{-1/5}$ and a union bound over at most $N^r$ sets work for $p>2r+2$. Thus for every fixed $q$ the correlations for all nonempty sets of at most $q$ offsets tend uniformly to zero in probability. Fourier inversion on the binary cube gives asymptotically uniform pattern frequencies.

Building the root and squaring gives $c_N\le1/2+o(1)$ for positive roots. By \eqref{code} and injectivity, the fraction with cost at most $\lfloor s/\lceil\log s\rceil\rfloor$ tends to zero, since the log count is at most
$s-s\log\log s/\log s+O(s/\log s)$.
Both conclusions persist on the upper half of the root interval.

Among roots in this half whose squares exceed the cost threshold, maximize the largest $j\le N$ for which every nonempty set of at most $j$ offsets has absolute correlation at most $1/j$, allowing $j=0$ vacuously. Take the least maximizer, using $2^{s-1}$ if the search is empty or $s=1$. All tests are finite by enumeration of chains up to the threshold. The maximum tends to infinity, and the selected square has complexity $O(1)$ given $N$.
\end{proof}

The example separates the two bounds from the cost. A violation of submodularity would require these gaps to occur in a particular arrangement on overlapping sets of outputs.

\appendix
\section{Realizing linear ranks to second order}\label{rankproof}

We prove Theorem~\ref{second}. The construction in Section~\ref{real} lets the prescribed digits depend on earlier digits. Here a source block may arrive at exactly the same time as the block it determines. We impose the whole linear relation at once, allowing bounded errors from carries. The following lemma explains why these errors and signed coefficients do not spoil the cost estimate.

\subsection{Positive arithmetic on an affine slice}\label{slice}

Let $W\subseteq\mathbb R^s$ be a rational subspace of dimension $d$ containing a strictly positive vector. Fix bounded integral vectors $b,e$ and put $M=2^k$. For an integral vector
\[
 y\in[0,M)^s\cap(Mb+e+W)
\]
one can construct its nonzero entries from a bounded number of positive integers of total bit length at most $dk+O(1)$ using boundedly many additions, multiplications and shifts by at most $k$ bits. The bounds depend only on $W$ and the bounds on $b,e$.

To prove this, first observe that in any fixed rational subspace the nonnegative cone has finitely many integral generating rays. Express a nonnegative integral vector as a combination of independent rays, eliminating dependences if necessary. Round the coefficients down. The residual is integral, nonnegative and bounded. Rays meeting a bounded coordinate have bounded coefficients. Thus the number of unbounded coefficients is at most the dimension remaining after setting all bounded coordinates to zero. Each coefficient is at most the largest entry of the vector.

When $\min y$ is bounded, use $(y,1)$ in the space spanned by $(W,0)$, $(b,0)$ and $(e,1)$. The last coordinate and a smallest coordinate of $y$ are independent on this space since $W$ contains $v>0$. At most $d$ unbounded coefficients remain.

For the general case let $\rho$ be a covering radius of $W\cap\mathbb Z^s$ in $W$ for the maximum norm. Choose $C$ with $C\min v>\rho+\|e\|_\infty+1$ and $K>C\max v+\rho+\|e\|_\infty+2$. We may assume $\min y\ge K$. Let $B$ be the largest power of two at most $\min y/K$. Then $B$ divides $M$. Choose
\[
 R\in (M/B)b+(W\cap\mathbb Z^s),\qquad
 \|R-((y-e)/B-Cv)\|_\infty\le\rho .
\]
This is possible since the point being rounded belongs to $(M/B)b+W$. The choices give $0\le R\le y/B$ and $\min R<2K$. Also $t=y-BR$ lies in $e+W$ and has size $O(B)$.

Apply the ray decomposition to $R$ in the span of $W,b$, and to $(t,1)$ in the span of $(W,0),(e,1)$. Each has one bounded coordinate imposing a nontrivial constraint. The total bit length required is at most $d\log(M/B)+d\log B+O(1)$. Recover $y$ by a shift and addition.

\subsection{Placing the rows}

Use $b_i,p_i,r_0$ and the order in \eqref{deficits}. Removing private weights preserves our class of ranks. Indeed, in each configuration split off from each space a complement to its intersection with the sum of all the others. These complements are independent of each other and of the remaining spaces, as one sees by reducing a relation modulo the other tracks in turn. Their aggregate weight on $i$ is $r(U)-r(U\setminus\{i\})\ge p_i$. Retain the excess as a separate private summand.

Write $r_0$ as a sum of ranks with positive weights $\lambda_h$. In each summand choose on track $i$ a basis of the intersection with the span of preceding tracks and a complementary space $F_i$. Call the basis vectors dependent rows and the eventual basis of $F_i$ free rows. The $F_i$ form a direct sum. All rows in summand $h$ receive width $\lfloor L\lambda_h\rfloor$. On track $i$ also reserve a zero block of width $\lfloor L(b_i-r_0(i))\rfloor$.

Use bit positions $[0,\lfloor Lb_i\rfloor)$ on track $i$, leaving the final $p_iL+O(1)$ bits unrestricted. In order of tracks place the dependent rows and zero blocks consecutively on a single time axis. Write $[D_{i-1},D_i)$ for the interval assigned to track $i$, with $D_0=0$. Since the free rows through $i$ count the rank of the prefix in each summand, rounding down gives
\[
 D_i\le L\left(\sum_{j\le i}b_j-r_0([i])\right)\le Lb_i.
\]
Thus every assigned interval fits. The total width of all rows and the zero block on each track is at most $\lfloor Lb_i\rfloor$, with only $O(1)$ positions to spare.

For each $F_j$ scan later dependent rows of its summand in time order. Project them onto $F_j$ along the other free spaces. Retain each projection independent of the preceding ones and complete to a basis. A dependent row thus requests at most one new free row on each earlier track, of its own width. On track $j$ pack the free rows across all summands in order of first request, unrequested rows last, starting at zero and skipping $[D_{j-1},D_j)$.

Consider a dependent row starting at $t$ and a source track $j$. The total width $q$ of free rows previously requested there is at most $t-D_j$, since their first requests occupy disjoint intervals after $D_j$. They are therefore finished by $t$. Bit $u$ of a new source occurs no later than
\[
 q+u+D_j-D_{j-1}\le t+u .
\]
This is the only timing inequality we need.

In each summand orient all rows so that a single rational linear functional takes positive values on them. Such a functional exists by avoiding finitely many hyperplanes before choosing signs. Multiply dependent rows by positive integers to clear denominators in their expansions in the free rows. The ranks and the timing inequality are unchanged.

\subsection{Imposing the relations}

A free row may split in two where it skips the occupied interval. Cut all rows of the same summand at the union of these offsets measured from the beginning of each row. This gives boundedly many pieces. For a dependent piece on track $i$ starting at $t$, write $h_j$ for its integral coefficients on source pieces starting at $s_j\le t$ on tracks $i(j)<i$. With $z_i$ as in the proof of Theorem~\ref{exact}, form
\[
 F(u)=z_i(u)-\sum_j h_j2^{s_j-t}z_{i(j)}(u).
\]
For a zero block use $F=z_i$. Multiplying by $2^t$ aligns each source with its target, whatever the delay.

On a common subinterval of $(1,2)$ of length bounded below, all these derivatives have absolute values bounded above and away from zero, uniformly in $L$. Indeed the coefficients range over a compact box with the coefficient of $u^{a_i}$ bounded away from zero. The derivatives of distinct positive powers are linearly independent, as is seen by putting $u=\exp x$. For each limiting list of functions choose a point avoiding the zeros of all the derivatives. By continuity the bounds persist on a small interval for all nearby lists. Compactness gives uniform constants since there are only finitely many lists of row indices and coefficients $h_j$.

Fix a sufficiently large constant integer $S$. Ignore pieces of width $w\le2S$. For every other prescribed piece set $k=w-2S$, $M=2^k$ and require
\[
 \{2^{t+S}F(u)\}\in[0,1/M),
\]
where braces denote fractional part. Work in time order inside the common interval. A parent of length at least $c\,2^{-t}$ for fixed small $c>0$ spans many periods under the scaled function. A full occurrence has preimage length at least a constant times $2^{-t-w+S}$. Keep a half-open subinterval of length $2^{-t-w}$, shrinking freely through skipped slots. If $D_m>0$, at least one piece has width greater than $2S$ for large $L$. Indeed $D_m$ is a sum of floors of fixed nonnegative multiples of $L$, and the number of pieces is bounded. From the first such piece onwards we retain the full stated length even through skipped slots. This leaves at least $2^{L-D_m}$ grid points, even when $D_m=L$. If $D_m=0$ take the entire input range. In either case
\[
 D_m=L(A(U)-r(U))+O(1).
\]

Let $Y$ be the middle $k$ bits of the target, that is, $\lfloor M2^{t+S}z_i\rfloor$ modulo $M$, and define $Y_j$ similarly at $s_j$. Multiplying the fractional part condition by $M$ and taking floors gives
\[
 Y-\sum_j h_jY_j=Mb+e,\qquad |e|\le 1+\sum_j|h_j|
\]
for integers $b,e$. Also $b$ is bounded since the words lie in $[0,M)$. For a zero block $Y=0$ exactly. No source bits need to be fixed in advance.

\subsection{Cost and description length}

For each common piece of a summand, the middle words on all rows now belong to a slice as in Section~\ref{slice}. Here $W$ is the image of the map evaluating linear functionals on the rows, with offsets zero on the free rows. On projecting to tracks $I$, the image still contains a positive vector whenever any rows remain, and its dimension is the rank on $I$. Adding the unrestricted tails and $O(1)$ discarded bits gives total operand length at most $r(I)L+O(1)$. Equation~\eqref{uppercost} and $O(H)$ steps for shifts and assembly give $c_L(I)\le\beta r(I)+O(1/H)$.

For each piece choose a maximal independent set of rows on the selected tracks. Record their word values and the offsets $Mb+e$. Subtracting the offsets gives evaluations on a basis, from which all projected values follow by linearity and restoration of the offsets. Given the projection, extend the basis to the full row span and record only the additional word values and the offsets. Lengths, cuts, offsets and the fixed rational relations require $O(H)$ bits, with no description of the real exponents. Including the necessary raw bits gives
\[
 C(P_I\mid L)\le r(I)L+O(H),\qquad
 C(P_U\mid P_I,L)\le (r(U)-r(I))L+O(H).
\]
Put $t=\lfloor r(U)L-(K+2)H\rfloor$ with $K$ as in Lemma~\ref{volume}. By \eqref{rare} the fraction of constructed inputs with $C(P_U\mid L)\le t$ is $O(L^{-2})$ if $t\ge0$ and zero otherwise. The chain rule and \eqref{lowercost} give the two lower bounds simultaneously. This proves Theorem~\ref{second}.

\end{document}